\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={The vertex index of the affine-regular hexagon},
 pdfauthor={Robert Barritz},
 pdfsubject={Preprint, Version 1, 28 October 2026},
 pdfkeywords={vertex index, affine-regular hexagon, convex geometry}}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Cstar}{C_*}
\PaperTitle{The vertex index of the affine-regular hexagon}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{28 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
The vertex index of an origin-symmetric planar convex body minimizes the
sum of the gauges of the vertices of an enclosing polygon. We give an analytic
proof that the affine-regular hexagon has vertex index \(3+2\sqrt2\).
The infimum among enclosures with five actual vertices is \(6\), whereas a
family of noncentral quadrilaterals attains the unrestricted minimum.
A vertex-slide lemma reduces the problem to supporting polygons, and a
complete contact-pattern analysis yields the lower bounds.
The hexagon value corrects an asserted equality in the vertex-index
literature. With Asplund's equality case and compactness, it also gives a
non-explicit uniform planar upper bound strictly below \(6\).
\end{abstract}
\PaperAssuranceStatus{The results are candidate results under AIM-R v2.6
\cite{AIMR}, supported by analytic proofs and recorded adversarial AI review
of the manuscript and proof components, together with a fresh-context
exposition audit. The threshold for established status has not been met.}

\section{Introduction and results}
For an origin-symmetric convex body \(K=-K\subset\R^2\) with \(0\) in its
interior, set \(\norm{x}_K=\inf\{t>0:x\in tK\}\).
The ordinary vertex index of Bezdek and Litvak \cite{BL} is
\begin{equation}\label{eq:index}
 V(K)=\inf\left\{\sum_{i=1}^n\norm{p_i}_K:
 K\subset\conv\{p_1,\ldots,p_n\},\ n<\infty\right\}.
\end{equation}
An enclosure is \emph{irredundant} when its listed vertices are precisely its
distinct actual extreme vertices. Let \(V_5(K)\) be the infimum over
irredundant five-vertex enclosures. The centered-parallelogram restriction is
\[
 W(K)=\inf\{2(\norm u_K+\norm v_K):u,v\text{ independent},\
                    K\subset\conv\{\pm u,\pm v\}\}.
\]
Consider
\[
 H=\conv\{\pm(1,0),\pm(0,1),\pm(1,1)\},\qquad
 N(x,y)=\norm{(x,y)}_H=\max\{|x|,|y|,|x-y|\}.
\]
Every origin-symmetric affine-regular hexagon is linearly equivalent to \(H\);
these indices are invariant under invertible linear maps.

\begin{theorem}\label{thm:main}
Put \(\Cstar=3+2\sqrt2\). Then \(V(H)=W(H)=\Cstar\), and \(V_5(H)=6\) is attained.
The ordinary minimum is attained by noncentral quadrilaterals as well as by
a centered parallelogram. Proposition~\ref{prop:witnesses} gives an explicit
one-parameter family.
\end{theorem}

Bezdek and Litvak prove \(4\le V(K)\le6\) in the plane
\cite[Theorem 4.1(ii)]{BL}. Their abstract and Remark 2 following that theorem
also assert equality \(6\) for affine-regular hexagons.
Theorem~\ref{thm:main} contradicts that equality assertion.
A short rational enclosure already detects the discrepancy. With
\(u=(12/7,6/7)\) and \(v=(0,6/5)\),
\[
 (1,0)=\tfrac7{12}u-\tfrac5{12}v,\quad
 (0,1)=\tfrac56v,\quad
 (1,1)=\tfrac7{12}u+\tfrac5{12}v.
\]
The absolute coefficient sums are at most \(1\), so
\(H\subset\conv\{\pm u,\pm v\}\), of cost \(204/35<6\).
This does not affect the inequality \(V(K)\le6\), or identify vertex index
with the distinct illumination parameter of \cite[Section 3]{BL}.

The obstacle to the exact value is excluding cheaper noncentral polygons.
A local vertex-slide lemma first makes every side of an attained minimum
supporting. Successive normals then lie on the six edges of \(H^\circ\).
Their cyclic edge-label gaps sum to six. Four intersection-cost formulas
and three elementary reductions cover all quadrilaterals and pentagons.
The lower bound uses no numerical minimization.

\section{Supporting minima and vertex counts}
The first observation also applies to asymmetric convex gauges.

\begin{lemma}[Vertex slide]\label{lem:slide}
Let \(K\subset\R^2\) be a convex body with \(0\in\operatorname{int}K\).
An irredundant enclosing polygon with a side disjoint from \(K\) is not a
local minimum of the vertex-gauge sum within its same-cardinality class.
\end{lemma}
\begin{proof}
Let \(p\) be an endpoint of a side \(E\) missing \(K\).
The line of \(E\) meets the polygon only in \(E\), so it has positive
separation from the compact set \(K\); in particular \(\norm p_K>1\).
If the other incident side \(F\) also misses \(K\), move only \(p\) a small
distance toward \(0\). Both changed side inequalities still contain \(K\),
and positive homogeneity strictly decreases its gauge.

If \(F\) meets \(K\), take \(q\in F\cap K\) and replace \(p\) by
\(p_\varepsilon=(1-\varepsilon)p+\varepsilon q\).
The line of \(F\) stays fixed and the slack at \(E\) persists for small
\(\varepsilon>0\). Gauge convexity gives
\[
 \norm{p_\varepsilon}_K
 \le(1-\varepsilon)\norm p_K+\varepsilon\norm q_K<\norm p_K.
\]
In either case the finitely many strict nonincident vertex-side inequalities
persist for a sufficiently small move; the moved vertex and its neighbours
remain strict extreme vertices. Enclosure, convexity and the number of actual
vertices are preserved, while only one cost term changes.
\end{proof}

\begin{lemma}\label{lem:attain}
Whenever enclosures with at most \(m\) vertices exist, their gauge sum has an
attained minimum. An irredundant minimizing enclosure has supporting sides.
\end{lemma}
\begin{proof}
Fix one feasible cost \(r\), use \(m\) point slots with unused slots equal to
\(0\), and restrict to \(\sum_i\norm{p_i}_K\le r\).
All slots belong to the compact set \(rK\).
The cost sublevel and the condition that the slots' convex hull contains
\(K\) are closed, so the sum attains a minimum.
An extra nonzero non-extreme slot could be discarded to improve it.
After removing zero unused slots the minimizer is irredundant.
Apply Lemma~\ref{lem:slide}.
\end{proof}

Every actual extreme vertex of an enclosure has gauge at least \(1\):
a point in \(\operatorname{int}K\) is interior to the enclosing polygon.
Thus six or more vertices cost at least \(6\).
For symmetric planar \(K\), an enclosing triangle also costs at least \(6\).
Indeed, write \(0=\sum_{i=1}^3\alpha_i p_i\), with \(\alpha_i>0\) and
\(\sum_i\alpha_i=1\). For the triangle \(P\), its opposite rays give
\[
 \norm{p_i}_K=\norm{-p_i}_K\ge\norm{-p_i}_P
       =\frac{1-\alpha_i}{\alpha_i}.
\]
Summing and using \(\sum_i1/\alpha_i\ge9\) proves the bound.
Since \(H\) has an enclosure costing less than \(6\), its ordinary minimum
is attained by a supporting quadrilateral or pentagon.

\section{Supporting normals and intersection costs}
The polar \(L=H^\circ\) has counterclockwise vertices
\[
 v_0=(1,0),\ v_1=(0,1),\ v_2=(-1,1),\
 v_3=(-1,0),\ v_4=(0,-1),\ v_5=(1,-1).
\]
A supporting line is \(a\cdot x=1\), with
\(a=a_j(t)=(1-t)v_j+t v_{j+1}\), \(0\le t\le1\); indices on \(v\) are
modulo six.
First take distinct normals in interiors of these polar edges.
Lift the cyclic labels to integers \(J_1\le\cdots\le J_m\) and put
\(J_{m+1}=J_1+6\), \(d_i=J_{i+1}-J_i\).
Then \(\sum_i d_i=6\).
Boundedness requires every successive normal-angle gap to be less than
\(\pi\), so \(d_i\in\{0,1,2,3\}\).
For gap zero the parameters obey \(t<s\).
Since \(a_{j+3}(s)=-a_j(s)\), gap three requires \(t>s\);
a gap of at least four polar edges would have angular size at least \(\pi\).

For consecutive normals \(a_j(t),a_{j+d}(s)\), put \(u=1-t\), \(v=s\).
The intersection gauge is
\begin{equation}\label{eq:kernels}
 \begin{aligned}
 K_0&=1,& K_1&=f(u,v)=\frac{u+v}{u+v-uv},\\
 K_2&=g(u,v)=\frac{1+\max\{u,v\}}{1-uv},&
 K_3&=h(u,v)=\frac2{1-u-v}.
 \end{aligned}
\end{equation}
Here \(h\) requires \(u+v<1\), and \(g(1,1)\) is excluded.
Direct inversion on starting edge zero gives
\[
\begin{array}{c|c}
d&\text{intersection}\\ \hline
0&(1,1)\\
1&(1-t,\,1-t+s)/(1-t+ts)\\
2&(1-t-s,\,2-t)/(1-s+ts)\\
3&(-t-s,\,2-t-s)/(t-s).
\end{array}
\]
The variables \(u=1-t\) and \(v=s\) are affine edge parameters, measured
from the end of the first normal's edge and the start of the second's.
The denominators in the table become
\(1-t+ts=u+v-uv\), \(1-s+ts=1-uv\) and \(t-s=1-u-v\).
For gap one, \(y=(u+v)/(u+v-uv)\) dominates \(|x|\) and \(|x-y|\).
For gap two,
\[
 x=\frac{u-v}{1-uv},\qquad y=\frac{1+u}{1-uv},\qquad
 y-x=\frac{1+v}{1-uv}.
\]
Here \(|x|\) is dominated by both \(y\) and \(y-x\), giving \(g\).
For gap three the difference is \(2/(t-s)\) and dominates.
Polar symmetries, acting on the primal plane by inverse transposes,
give the same formulas on every starting edge.

Set \(f(0,0)=1\), its unique continuous \emph{cost} limit, because
\(f(u,v)-1=uv/(u+v-uv)\to0\).
The intersection point itself need not have a unique limit.
The singular boundaries of \(g\) and \(h\) have infinite cost.
The three kernels are symmetric and nondecreasing in either argument.
We will use
\begin{align}
 f(u,0)&=1,&f(1,v)&=g(0,v)=1+v,\label{eq:ends1}\\
 f(u,1)&=g(u,0)=1+u,&g(1,v)&=h(0,v)=2/(1-v),\label{eq:ends2}
\end{align}
and their symmetric versions, on the finite domains.

Define the \emph{counted cost} of a cyclic normal configuration to be its
cyclic sum of the kernels \(K_0,f,g,h\), with \(K_0=1\) and \(f(0,0)=1\).
For an irredundant supporting polygon this equals its vertex-gauge sum.
A side parameter appears as \(v=t\) in its incoming term and \(u=1-t\)
in its outgoing term. At a finite boundary limit we retain every term in
this sum, even if normals coincide or an intermediate side becomes redundant.
Such a limiting configuration is a \emph{formal configuration}: it is used
only to bound this continuous counted cost, not as an irredundant polygon.

Normals on the same polar edge give supporting lines through one vertex of
\(H\). We call a block of two or three such normals a \emph{doubled} or
\emph{tripled contact}, respectively; more generally it is a repeated contact.
A gap-zero pair therefore has intersection at that vertex of \(H\), with
unit cost. To \emph{widen} a block means moving its first and last normals
to the endpoints of their polar edge, retaining the internal unit terms.
The external kernel arguments then become zero, as used below.
Normals at polar vertices follow by continuity: an irredundant supporting
polygon has positive successive determinants and strict nonincident
vertex-side inequalities. Small perturbations into incident polar edges
preserve these conditions and make its vertices and cost converge.
It suffices to bound interior-edge configurations and their counted cost
limits. Coincident-normal limits retain every internal unit cost.

\subsection{Three reductions}
\paragraph{Adjacent unit gaps.}
The function \(f\) is separately concave:
\[
 f_{uu}(u,v)=-2v^2(1-v)/(u+v-uv)^3\le0,
\]
with the boundary cases obtained continuously.
If a side is incident to two unit gaps, its terms form a concave function
of its parameter. Moving that parameter to \(0\) or \(1\) cannot increase
the cost. Relabeling the endpoint on its other incident polar edge changes
\((1,1)\) to \((0,2)\) or \((2,0)\), with the same counted cost by
\eqref{eq:ends1}--\eqref{eq:ends2}.

\paragraph{Repeated contacts.}
For \(k\ge2\) consecutive normals on one polar edge, keep the \(k-1\)
internal unit costs and move the first parameter to \(0\) and the last to
\(1\). The external incoming and outgoing arguments decrease to \(0\).
Kernel monotonicity cannot increase the cost.
The same calculation bounds formal limits with \(k\ge3\), although such
a block is not itself irredundant.

\paragraph{Equalizing a double gap.}
Suppose a side with parameter \(t\) contributes \(u=1-t\) to an outgoing
gap-two term \(g(u,v)\), and its incoming gap is one.
If the preceding normal has parameter \(r\), that incoming term is
\(f(1-r,t)=f(c,1-u)\), where \(c=1-r\) is fixed.
Thus the two incident terms, which are the only ones changed by moving
this side, have sum \(\Phi(u)=g(u,v)+f(c,1-u)\).
For \(0\le c\le1\), \(0\le v<1\) and \(v\le u\le1\), the derivative
on the nonsingular interior satisfies
\begin{equation}\label{eq:monotone}
 \Phi'(u)=\frac{1+v}{(1-uv)^2}
       -\frac{c^2}{[1-(1-c)u]^2}\ge v\ge0.
\end{equation}
Indeed \(0<1-uv\le1\) and \(1-(1-c)u\ge c\).
The first term is at least \(1+v\), the second at most \(1\).
For \(c=0\) the \(f\) term is constant; continuity handles finite endpoints.
Thus the larger argument of a \(g\) term can be decreased to the smaller
without increasing the cost whenever that side is incident to a unit gap.
For the mirror case \(v>u\), the side with parameter \(s=v\) has an outgoing
unit-gap term \(f(1-v,r)=f(r,1-v)\). Set \(c=r\) and exchange the roles
of \(u,v\); the same calculation lowers \(v\) to \(u\).

\section{The quadrilateral lower bound}\label{sec:quad}
Table~\ref{tab:quad} lists all nine gap types up to rotation and reversal
(44 ordered tuples). We bound the full parameter domains.
\begin{table}[ht]
\centering\small
\begin{tabular}{ll}
\toprule
Representative&Reduction or bound\\ \midrule
\((0,0,3,3)\)&Tripled contact: at least \(10\)\\
\((0,3,0,3)\)&Two doubled contacts: at least \(6\)\\
\((0,1,2,3),(0,1,3,2),(0,2,1,3)\)&The three cases in \eqref{eq:threecases}\\
\((0,2,2,2)\)&Repeated-contact bound \(\Cstar\)\\
\((1,1,1,3)\)&Unit-gap move to a zero-gap case\\
\((1,1,2,2)\)&Unit-gap move to \((0,2,2,2)\)\\
\((1,2,1,2)\)&Two double-gap equalizations\\
\bottomrule
\end{tabular}
\caption{All quadrilateral gap types; reflection allows reversal.}\label{tab:quad}
\end{table}

\subsection{A zero gap}
For positive gaps \((2,2,2)\), widen the doubled contact to get
\[
 1+g(0,t)+g(1-t,s)+g(1-s,0)=5-u-v+g(u,v),\quad u=1-t,\ v=s.
\]
On \(u\ge v\), the derivative in \(u\) is
\(-1+(1+v)/(1-uv)^2\ge0\).
By symmetry the minimum is on \(u=v=x\).
Putting \(y=1-x>0\) gives
\begin{equation}\label{eq:square1}
 5-2x+\frac1{1-x}=3+2y+\frac1y\ge\Cstar,\qquad
 3+2y+\frac1y-\Cstar=\frac{(\sqrt2\,y-1)^2}{y}.
\end{equation}
For positive gaps \((3,2,1)\), the three doubled-contact positions,
up to reversal, give
\begin{align}
 2+t+f(1-t,s)+2/s&\ge6,\notag\\
 2+g(1-t,s)+2/s&\ge6,\label{eq:threecases}\\
 4-s+2/(t-s)&\ge6\quad(0\le s<t\le1).\notag
\end{align}
For the first, \(f(u,s)+2/s\), with \(u=1-t\), decreases on \(0<s\le1\):
its derivative is at most \(-1/s^2\), since \(u+s-us\ge s\) and \(u\le1\).
At \(s=1\) the full expression is \(6\).
For the second use \(g(1-t,s)\ge1+s\) and \(s+2/s\ge3\).
For the third use \(t\le1\) and
\[
 4-s+\frac2{1-s}-6=\frac{s(1+s)}{1-s}\ge0.
\]
Positive gaps \((3,3)\) give \(2+2+2=6\) when each contact is doubled.
A tripled contact gives \(2+2/t+2/(1-t)\ge10\).
This covers all zero-gap arrangements.

\subsection{Positive gaps}
For \((3,1,1,1)\), an adjacent-unit-gap move produces a \((3,2,1,0)\)
arrangement, bounded by \(6\). Adjacent double gaps \((2,2,1,1)\)
similarly reduce to \((2,2,2,0)\), bounded by \(\Cstar\).

For alternating gaps \((2,1,2,1)\), the cost is
\[
 g(1-a,b)+f(1-b,c)+g(1-c,d)+f(1-d,a).
\]
Apply \eqref{eq:monotone} to equalize the arguments of the first \(g\)
downward, then do the same for the second \(g\).
Each move changes only that \(g\) and its incident \(f\), leaving the other
\(g\)'s two parameters unchanged. Both equalities are preserved.
Write \(1-a=b=x\), \(1-c=d=y\), \(A=1-x\), \(B=1-y\).
Finite cost gives \(A,B>0\). With \(z=1/A+1/B\ge2\),
\begin{equation}\label{eq:square2}
 \frac1A+\frac1B+\frac{2(A+B)}{A+B-AB}
 =z+\frac{2z}{z-1}=3+(z-1)+\frac2{z-1}\ge\Cstar.
\end{equation}
The excess is \((z-1-\sqrt2)^2/(z-1)\).
Thus every supporting quadrilateral costs at least \(\Cstar\).

\section{Pentagons and exact attainment}\label{sec:pent}
A gap three contributes at least \(2\), and every other term at least \(1\);
such pentagons cost at least \(6\).
Without a gap three, if \(k\) gaps equal \(2\), then \(k-1\) equal zero
and \(6-2k\) equal one. Hence \(k=1,2,3\).
Table~\ref{tab:pent} lists the seven types without a gap three;
the other ten of the seventeen types have the immediate bound above.
\begin{table}[ht]
\centering\small
\begin{tabular}{ll}
\toprule
Representative&Case\\ \midrule
\((1,1,1,1,2)\)&Unit-gap move to \(k=2\)\\
\((0,1,1,2,2)\)&Adjacent doubles; split at \((2,1)\)\\
\((0,1,2,1,2)\)&Alternating positive gaps\\
\((0,1,2,2,1)\)&Adjacent doubles; split at \((1,1)\)\\
\((0,2,1,1,2)\)&Adjacent doubles; split at \((2,2)\)\\
\((0,2,0,2,2)\)&Two doubled contacts\\
\((0,0,2,2,2)\)&One tripled contact\\
\bottomrule
\end{tabular}
\caption{All pentagon types without a gap three.}\label{tab:pent}
\end{table}

For \(k=1\), adjacent unit gaps reduce to \(k=2\).
For \(k=2\), widen the doubled contact. The four positive gaps are
\((2,2,1,1)\), with four arrangements:
\begin{enumerate}
\item Alternating: \(3+t+f(1-t,s)+g(1-s,r)\).
Decrease \(r\) to zero. With \(u=1-t\), this is at least
\(6-u-s+f(u,s)\ge6\), since \(f(u,s)\ge u+s\);
at \(u=s=0\), the convention \(f(0,0)=1\) gives the bound \(7\ge6\).
\item Adjacent, split at \((2,2)\):
\(4+t-r+f(1-t,s)+f(1-s,r)\).
Concavity in \(s\) gives endpoint values \(6+t,7-r\), both at least \(6\).
\item Adjacent, split at \((1,1)\):
\(3+g(1-t,s)+g(1-s,r)\).
Increase \(t\) to one and decrease \(r\) to zero, obtaining
\(3+(1+s)+(2-s)=6\).
\item Adjacent, split at \((2,1)\):
\(3+t+g(1-t,s)+f(1-s,r)\).
Decrease \(r\) to zero and use \(g(1-t,s)\ge2-t\), obtaining \(6\).
\end{enumerate}
These are precisely the cyclic kernel sums after widening the repeated
contact. Free parameters lie in \([0,1]\), excluding infinite singularities.
For \(k=3\), two doubled contacts give
\[
 2+g(0,0)+g(0,t)+g(1-t,0)=6.
\]
A tripled contact adds one unit to the \((0,2,2,2)\) quadrilateral
expression, giving at least \(\Cstar+1>6\).
This completes the supporting-pentagon bound.

\begin{proposition}[Attaining enclosures]\label{prop:witnesses}
Set \(A=1+1/\sqrt2\), \(B=(1+\sqrt2)/2\).
For \(|b|\le B-1\), put \(a=-b/\sqrt2\). The cyclic vertices
\[
 (A,A/2+a),\quad(0,B+b),\quad(-A,-A/2+a),\quad(0,-B+b)
\]
give an enclosing quadrilateral of cost \(\Cstar\), noncentral exactly
when \(b\ne0\). The irredundant pentagon
\[
 (1,1),\quad(0,1),\quad(-1,0),\quad(-1,-3/2),\quad(1,-1/2)
\]
encloses \(H\) and costs \(6\).
\end{proposition}
\begin{proof}
Put \(\delta=1/\sqrt2\), \(U=B+b\), \(D=B-b\).
Then \(U,D\ge1\), \(U+D=1+\sqrt2\), and the four vertices are
\((A,\delta D),(0,U),(-A,-\delta U),(0,-D)\).
They are successive intersections of the inward halfplanes
\[
 \begin{aligned}
 y&\le U+(1-U)x,&y&\le U(x+1),\\
 y&\ge-D+(1-D)x,&y&\ge D(x-1).
 \end{aligned}
\]
All six vertices of \(H\) satisfy the four inequalities.
Since \(\delta D,\delta U\in[\delta,1]\), the gauges are \(A,U,A,D\),
of sum \(\Cstar\). The two diagonal segments cross in their relative
interiors even at the parameter endpoints. Their midpoints are \((0,a)\)
and \((0,b)\), equal exactly when \(b=0\).

For the pentagon, the supporting lines are \(y=1,y=x+1,x=-1,y=x/2-1,x=1\).
Their inward halfplanes contain \(H\), all five turns are strict, and the
gauges are \(1,1,1,3/2,3/2\).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1]
\begin{scope}[xshift=-2.5cm]
\fill[gray!22] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
\draw[thick] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
\draw[very thick] (1.707107,.707107)--(0,1.414214)--(-1.707107,-1)--(0,-1)--cycle;
\draw[densely dashed,gray] (1.707107,.707107)--(-1.707107,-1);
\draw[densely dashed,gray] (0,1.414214)--(0,-1);
\node at (0,-1.9) {\small A noncentral minimizer};
\end{scope}
\begin{scope}[xshift=2.3cm]
\fill[gray!22] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
\draw[thick] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
\draw[very thick] (1,1)--(0,1)--(-1,0)--(-1,-1.5)--(1,-.5)--cycle;
\node at (0,-1.9) {\small An attaining pentagon};
\end{scope}
\end{tikzpicture}
\caption{The shaded body is \(H\). Left: the family at \(b=B-1\), with
different diagonal midpoints. Right: the pentagon attaining \(V_5(H)=6\).
Exact coordinates certify containment and cost.}\label{fig:witness}
\end{figure}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
The cardinality reduction and Lemma~\ref{lem:attain} reduce \(V(H)\) to
supporting quadrilaterals and pentagons, costing at least \(\Cstar\) and
\(6\), respectively. Proposition~\ref{prop:witnesses} matches the first
bound; at \(b=0\) it is centered. Thus \(V(H)=W(H)=\Cstar\).

Suppose a genuine pentagon had cost \(r<6\).
The closure of the class of ordered genuine-pentagon configurations costing
at most \(r\) is compact in \((rH)^5\). The limiting hull still encloses \(H\),
and every slot retains gauge at least \(1\).
If fewer than five distinct slots remain extreme, discard at least one
slot while retaining the hull. The remaining enclosure costs at least
the already proved \(V(H)=\Cstar\), and the discarded slots cost at least
\(1\). The slot sum is then at least \(\Cstar+1>6\), a contradiction.
The minimum over this closure would therefore remain a genuine pentagon
and minimize within its same-cardinality class. Lemma~\ref{lem:slide} makes
it supporting, and the supporting-pentagon bound proved in this section
gives cost at least \(6>r\), a contradiction.
The explicit pentagon proves \(V_5(H)=6\) with attainment.
\end{proof}

\section{A consequence for the universal planar bound}\label{sec:gap}
Use multiplicative Banach--Mazur distance
\[
 d(K,L)=\inf\{\lambda\ge1:K\subset TL\subset\lambda K,\
                                      T\text{ invertible linear}\}.
\]
Asplund \cite[Theorem 1]{Asplund} proves \(d(K,S)\le3/2\) for the
parallelogram class \(S\), with equality only for the affine-regular
hexagon class. His metric is logarithmic; see also \cite[Introduction]{Lassak}.

\begin{corollary}\label{cor:uniform}
Over all origin-symmetric planar convex bodies,
\[
 \sup_K V(K)\le\sup_K W(K)<6.
\]
\end{corollary}
\begin{proof}
Transport under \(K\subset TL\subset\lambda K\) gives
\(W(K)\le\lambda W(L)\); interchanging the bodies gives the reverse
comparison. Thus \(W\) is continuous in Banach--Mazur distance.
A parallelogram encloses itself with cost \(4\), so \(W(S)\le4\).
For \(K\) outside the affine-regular hexagon class, Asplund's equality
necessity gives \(d(K,S)<3/2\), and hence
\[
 W(K)\le d(K,S)W(S)\le4d(K,S)<6.
\]
At the hexagon, even the rational enclosure gives \(W(H)<6\).
Only Asplund's upper bound and equality necessity are used; the separate
value \(d(H,S)=3/2\) is unnecessary.

A compact normalization makes this pointwise inequality uniform.
Choose \(u,v\in K\) maximizing \(|\det(u,v)|\), and map them to \(e_1,e_2\).
The image contains the diamond \(\conv\{\pm e_1,\pm e_2\}\) and lies in
\([-1,1]^2\): either coordinate larger than \(1\) in absolute value would
contradict determinant maximality.
The family of all symmetric bodies between these fixed sets is Hausdorff
compact. Indeed their support functions are uniformly bounded and uniformly
Lipschitz, and uniform limits preserve the containment bounds.
The fixed interior diamond converts this convergence into multiplicative
containment with factors tending to \(1\), hence Banach--Mazur convergence.
This family represents every affine class.
The continuous function \(W\) attains its maximum there, and each value
is strictly below \(6\). Finally \(V\le W\).
\end{proof}
This consequence needs only the strict hexagon upper witness, not the
quadrilateral lower-bound classification. It gives no explicit gap size
or sharp universal maximum.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The ordinary index allows all finite point lists; the pentagon assertion
requires five actual extreme vertices. Minimizing quadrilaterals need not
be central. The equality \(V(K)=W(K)\) for every origin-symmetric planar
body remains open in this work. Corollary~\ref{cor:uniform} uses Asplund's
equality condition and does not identify a sharp universal constant.

\paragraph{Research standard, status and verification.}
Preparation follows AIM-R v2.6 Accepted \cite{AIMR}.
The principal results retain candidate status under that standard.
Their support is the analytic argument above; finite exact diagnostics
are supplementary. Adversarial AI review examined the manuscript and its
proof components, and a fresh-context audit reconstructed representative
proof mechanisms from the article alone. The accompanying report records
the reviewed edition, recommended clarifications and affected-edition checks.
No human mathematical examination is documented; the proofs have not
been formalized.

\paragraph{AI assistance and actual human assessment.}
OpenAI GPT systems assisted with mathematical derivation, computation,
literature assessment and exposition.
ChatGPT (OpenAI) provided adversarial review of proof components.
Claude (Anthropic) provided final-cycle adversarial manuscript review and
a separately reported fresh-context exposition audit, in addition to earlier
component review; the report records their earned scopes.
Robert Barritz selected the target and directed its scope and review process,
and retains responsibility for release decisions and corrections.

\paragraph{Tools and computational resources.}
The proof is analytic.
Supplementary Python checks use exact rational and \(\mathbb Q(\sqrt2)\)
arithmetic; the full-interval witness check uses affine endpoint inequalities.
Numerical searches aided exploration but give no lower-bound certificate.
Inspecting the proof or running the exact checks requires no external AI
service, numerical optimizer or specialized hardware.

\paragraph{Reproducibility and supporting material.}
The accompanying \nolinkurl{PLANAR_VERTEX_INDEX_SUPPORT_V1_20261028.zip}
contains the source, exact checking scripts, claim-to-proof map, assurance
record and \emph{Verification and Reproducibility Report}, version 1
(\nolinkurl{PLANAR_VERTEX_INDEX_VERIFICATION_REPORT_V1_20261028.pdf}).
Start with its \nolinkurl{README.txt}.
File integrity, witness certification, finite diagnostics and the
continuous proof have separately stated scopes.

\paragraph{Reuse and declarations.}
Original article text and original project support are offered under
CC0 1.0 Universal; cited third-party works retain their own rights.
The support identifies its provenance and scope.

\paragraph{Corrections.}
Questions and possible corrections may be sent through
\url{https://tally.so/r/XxVr7O}, identifying the edition and affected statement.
Released editions will be preserved and substantive corrections linked to
the versions they affect. The author retains correction responsibility under
the AIM-R process.

\end{document}